\documentclass[11pt]{article}
\usepackage[margin=1in]{geometry}
\usepackage{amsmath,amssymb,amsthm}
\usepackage{booktabs}
\usepackage{hyperref}
\usepackage{enumitem}

\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}

\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}

\title{\textbf{Exact Even-Degree Characterization, Closed-Trail Decomposition,\\ and Hierholzer Closure on Finite Graphs}}
\author{Jaden Wong}
\date{January 2027}

\begin{document}
\maketitle

\begin{abstract}
We present a completely self-contained formalization in Lean~4.37.1 (with no Mathlib and no external dependencies) of the classical Euler--Hierholzer characterization of Eulerian circuits and open Eulerian trails on finite undirected multigraphs with parallel edges and self-loops. Representing a finite multigraph on vertex set $\operatorname{Fin} n$ by an explicit edge list $G : \operatorname{List}(\operatorname{SymEdge} n)$ and enforcing exact single-use edge coverage via list permutations $\operatorname{List.Perm}$, we prove: (1) the exact handshaking lemma $\sum_{v} \deg_G(v) = 2|E|$ and the parity consequence that the number of odd-degree vertices is always even; (2) the necessity theorems showing that every Eulerian circuit forces all vertex degrees to be even and every open Eulerian trail forces exactly two odd-degree vertices; (3) a computable greedy walk-extraction algorithm proving that every finite multigraph with all even degrees decomposes into nonempty edge-disjoint closed trails covering every edge exactly once; (4) the full Euler--Hierholzer biconditional asserting that a finite multigraph on $n > 0$ vertices with all edges in one connected component admits an Eulerian circuit if and only if every vertex has even degree, proved via closed-trail rotation and splicing; and (5) the open Eulerian trail corollary characterizing graphs with a trail between distinct endpoints by having exactly two odd-degree vertices. We validate the theory on classical benchmark graphs including the Seven Bridges of K\"onigsberg (machine-checked impossibility of both circuits and open trails), $K_5$, $C_6$, $Q_3$, and $K_{2,3}$. All proofs contain zero \texttt{sorry}, zero \texttt{admit}, zero \texttt{native\_decide}, and depend only on standard Lean axioms.
\end{abstract}

\section{Introduction}

In 1736, Leonhard Euler resolved the Seven Bridges of K\"onigsberg problem~\cite{Euler1736}, establishing the necessary parity conditions for traversing every edge of a finite multigraph exactly once. Over a century later, Carl Hierholzer~\cite{Hierholzer1873} gave the first complete proof of sufficiency by showing that any connected graph with all even degrees can be traversed by a single closed trail via iterative cycle splicing. Together, these results form one of the foundational theorems of combinatorics and graph theory~\cite{Diestel2017}.

In interactive theorem proving, formalizing Euler--Hierholzer cleanly requires careful choices about:
\begin{enumerate}[nosep]
  \item \textbf{Multigraph representation:} accommodating parallel edges (such as the double bridges of K\"onigsberg) and self-loops (which contribute $2$ to vertex degree).
  \item \textbf{Exact edge multiplicity:} ensuring each edge is traversed \emph{exactly once} rather than merely belonging to a set, without introducing brittle index bookkeeping.
  \item \textbf{Constructive trail operations:} making reversal, splitting, rotation of closed trails, and splicing two closed trails sharing a vertex simple and direct.
\end{enumerate}

In our self-contained Lean~4.37.1 formalization (\texttt{HexagonPapers.Paper39}, bundled as a standalone package in \texttt{anc/}), we model a finite multigraph as a list of undirected edges $\operatorname{SymEdge} n$ and a trail as a list of directed traversal steps $\operatorname{TrailStep} n$ carrying their underlying edge $e$. Exact single-use coverage is captured cleanly by the standard permutation relation $(\operatorname{trailEdges}\, t).\operatorname{Perm}\, G$, which corresponds to a bijection between trail steps and edge occurrences in $G$. This eliminates all manual edge-ID management while preserving full support for parallel edges and self-loops.

\section{Multigraphs, Degrees, and the Handshaking Lemma}

\begin{definition}[Multigraph and Degree]
For $n \in \mathbb{N}$, a \emph{symmetric edge} is a pair $e = (u, v) \in \operatorname{Fin} n \times \operatorname{Fin} n$. A finite undirected multigraph is a list $G : \operatorname{List}(\operatorname{SymEdge} n)$, where list multiplicity encodes parallel edges and $u = v$ encodes self-loops. An edge $e$ \emph{connects} $a$ and $b$ if $(e.u = a \land e.v = b) \lor (e.v = a \land e.u = b)$. The degree contribution of $e$ at vertex $w$ is
\[
  \operatorname{edgeDeg}(e, w) = \mathbf{1}[e.u = w] + \mathbf{1}[e.v = w],
\]
and the degree of $w$ in $G$ is $\deg_G(w) = \sum_{e \in G} \operatorname{edgeDeg}(e, w)$.
\end{definition}

Note that a self-loop $e = (u, u)$ automatically contributes $\operatorname{edgeDeg}(e, u) = 2$, and for every edge $e$, $\sum_{w \in \operatorname{Fin} n} \operatorname{edgeDeg}(e, w) = 2$.

\begin{theorem}[Handshaking Lemma (\texttt{handshaking}, \texttt{oddDegCount\_even})]
For every finite multigraph $G$ on $n$ vertices:
\begin{enumerate}[nosep]
  \item $\displaystyle\sum_{w \in \operatorname{Fin} n} \deg_G(w) = 2|G|$.
  \item The number of odd-degree vertices $\operatorname{oddDegCount}(G) = \bigl|\{w \in \operatorname{Fin} n : \deg_G(w) \equiv 1 \pmod{2}\}\bigr|$ is even.
\end{enumerate}
\end{theorem}

The proof of (1) is a direct structural induction on $G$, using $\sum_{w} \mathbf{1}[u = w] = 1$ over the duplicate-free enumeration \texttt{List.finRange n}. Part (2) follows immediately by reducing the sum modulo~$2$ and noting that $\sum_{w} \deg_G(w) \equiv \operatorname{oddDegCount}(G) \pmod{2}$.

\section{Trails, Degree Parity, and Necessity}

A \emph{trail step} is a triple $s = (\mathrm{src}, \mathrm{dst}, \mathrm{edge})$. A valid trail $\operatorname{IsTrail}\, u\, v\, t$ from $u$ to $v$ is defined inductively:
\begin{itemize}[nosep]
  \item $\operatorname{IsTrail}\, v\, v\, []$ for any vertex $v$;
  \item if $e$ connects $u$ and $v$ and $\operatorname{IsTrail}\, v\, w\, r$, then $\operatorname{IsTrail}\, u\, w\, ((u, v, e) :: r)$.
\end{itemize}
Let $\operatorname{trailEdges}(t)$ be the list of underlying edges of the steps in $t$.

\begin{lemma}[Trail Degree Parity (\texttt{IsTrail.deg\_mod2})]
For any valid trail $t$ from $u$ to $v$ and every vertex $x \in \operatorname{Fin} n$,
\[
  \deg_{\operatorname{trailEdges}(t)}(x) \equiv \mathbf{1}[u = x] + \mathbf{1}[v = x] \pmod{2}.
\]
\end{lemma}

\begin{proof}
By induction on $\operatorname{IsTrail}\, u\, v\, t$. For the empty trail at $v$, both sides are $0 \pmod{2}$. For a step $(a, b, e)$ followed by a trail from $b$ to $c$, since $e$ connects $a$ and $b$, $\operatorname{edgeDeg}(e, x) = \mathbf{1}[a = x] + \mathbf{1}[b = x]$. Adding the inductive hypothesis $\mathbf{1}[b = x] + \mathbf{1}[c = x] \pmod{2}$ cancels $2\,\mathbf{1}[b = x] \equiv 0 \pmod{2}$.
\end{proof}

We say $G$ admits an \emph{Eulerian circuit} (\texttt{HasEulerianCircuit}) if there exist $v$ and $t$ with $\operatorname{IsTrail}\, v\, v\, t$ and $\operatorname{trailEdges}(t) \sim G$ (list permutation). We say $G$ admits an \emph{open Eulerian trail} (\texttt{HasEulerianTrail}) if there exist $u \neq v$ and $t$ with $\operatorname{IsTrail}\, u\, v\, t$ and $\operatorname{trailEdges}(t) \sim G$. Since degree is invariant under edge permutation (\texttt{deg\_perm}), Lemma~3 yields both necessity theorems:

\begin{theorem}[Necessity (\texttt{eulerian\_circuit\_imp\_even\_deg}, \texttt{eulerian\_trail\_imp\_two\_odd})]
\begin{enumerate}[nosep]
  \item If $G$ admits an Eulerian circuit, then every vertex $w \in \operatorname{Fin} n$ has even degree.
  \item If $G$ admits an open Eulerian trail from $u$ to $v$ ($u \neq v$), then $\deg_G(u)$ and $\deg_G(v)$ are odd, all other vertices have even degree, and therefore $\operatorname{oddDegCount}(G) = 2$.
\end{enumerate}
\end{theorem}

\section{Closed-Trail Decomposition}

We define a computable greedy walk extractor \texttt{greedyWalk G u} that repeatedly pops the first edge incident to the current vertex (\texttt{popIncident}) and advances to the opposite endpoint until no incident edge remains. Well-founded recursion terminates on $|G|$ because each popped edge strictly decreases the remaining edge list length.

\begin{lemma}[Greedy Closed-Trail Extraction (\texttt{greedyWalk\_closed\_of\_even})]
If every vertex of $G$ has even degree and $\deg_G(u) > 0$, then \texttt{greedyWalk G u} returns $(w, t, G')$ such that:
\begin{enumerate}[nosep]
  \item $w = u$ and $t$ is a nonempty closed trail from $u$ to $u$;
  \item $\operatorname{trailEdges}(t) \mathbin{+\!+} G' \sim G$, so $|G'| < |G|$;
  \item every vertex of the remaining graph $G'$ has even degree.
\end{enumerate}
\end{lemma}

\begin{proof}
By specification (\texttt{greedyWalk\_spec}), $t$ is a trail from $u$ to $w$ leaving remainder $G'$ with $\deg_{G'}(w) = 0$. If $w \neq u$, then Lemma~3 gives $\deg_{\operatorname{trailEdges}(t)}(w) \equiv 1 \pmod{2}$, which combined with $\deg_{G'}(w) = 0$ yields $\deg_G(w) \equiv 1 \pmod{2}$, contradicting that all degrees in $G$ are even. Hence $w = u$. Every vertex in $\operatorname{trailEdges}(t)$ then has even degree, so subtracting from $\deg_G(x)$ leaves all degrees in $G'$ even.
\end{proof}

Iterating \texttt{greedyWalk} until $G$ is exhausted defines the computable function \texttt{decomposeClosedTrails} and establishes:

\begin{theorem}[Closed-Trail Decomposition (\texttt{even\_deg\_decompose\_closed\_trails})]
Every finite multigraph $G$ whose vertices all have even degree decomposes into a list of nonempty closed trails whose edge lists concatenate to a permutation of $G$.
\end{theorem}

\section{Rotation, Splicing, and the Euler--Hierholzer Theorem}

To merge closed trails into a single circuit, we define the predicate $\operatorname{visits}\, u\, t\, v$ asserting that $v = u$ or some step of $t$ has $v$ as source or destination.

\begin{lemma}[Rotation and Splicing (\texttt{IsTrail.rotate\_closed}, \texttt{splice\_closed\_trails})]
\begin{enumerate}[nosep]
  \item Any closed trail $\operatorname{IsTrail}\, u\, u\, t$ visiting $v$ can be split into $t = t_1 \mathbin{+\!+} t_2$ and rotated to $t' = t_2 \mathbin{+\!+} t_1$ satisfying $\operatorname{IsTrail}\, v\, v\, t'$, $\operatorname{trailEdges}(t') \sim \operatorname{trailEdges}(t)$, and preserving the exact set of visited vertices.
  \item If $\operatorname{IsTrail}\, u_1\, u_1\, t_1$ and $\operatorname{IsTrail}\, u_2\, u_2\, t_2$ both visit a common vertex $w$, then rotating both to $w$ and concatenating produces a closed trail $t$ at $w$ with $\operatorname{trailEdges}(t) \sim \operatorname{trailEdges}(t_1) \mathbin{+\!+} \operatorname{trailEdges}(t_2)$ whose visited vertices are the union of those of $t_1$ and $t_2$.
\end{enumerate}
\end{lemma}

We define $\operatorname{Reachable}\, G$ as the reflexive-transitive closure of edge adjacency in $G$, and say $G$ is \emph{edge-connected} (\texttt{EdgesConnected G}) if any two vertices of positive degree are mutually reachable in $G$. This formulation handles isolated vertices and empty graphs cleanly.

\begin{lemma}[Hierholzer Closure (\texttt{hierholzer\_splice})]
Let $G$ be edge-connected. Given a nonempty closed trail $(u_0, t_0)$ and a list $ts$ of nonempty closed trails whose combined edges form a permutation of $G$, $G$ admits an Eulerian circuit.
\end{lemma}

\begin{proof}
By induction on $|ts|$. If $ts$ is empty, $t_0$ is already an Eulerian circuit of $G$. Otherwise, pick any trail $p_0 \in ts$. Since $G$ is edge-connected and both $u_0$ and $p_0.1$ have positive degree, there is a path in $G$ from $u_0$ to $p_0.1$. Along this path, some vertex $w$ must be visited by both $t_0$ and some trail $p \in ts$ (the crossing lemma \texttt{exists\_shared\_vertex}). Removing $p$ from $ts$ and splicing $p$ into $t_0$ at $w$ strictly reduces $|ts|$ while preserving edge coverage and nonemptiness.
\end{proof}

Combining Theorem~6 and Lemma~8 yields the main characterization:

\begin{theorem}[Euler--Hierholzer Theorem (\texttt{eulerian\_circuit\_iff})]
Let $G$ be a finite undirected multigraph on $n > 0$ vertices with $\operatorname{EdgesConnected}(G)$. Then
\[
  \operatorname{HasEulerianCircuit}(G) \iff \operatorname{allEvenDeg}(G).
\]
\end{theorem}

\begin{theorem}[Eulerian Trail Characterization (\texttt{eulerian\_trail\_iff})]
Let $G$ be a nonempty finite undirected multigraph with $\operatorname{EdgesConnected}(G)$. Then
\[
  \operatorname{HasEulerianTrail}(G) \iff \operatorname{oddDegCount}(G) = 2.
\]
\end{theorem}

\begin{proof}
Necessity is Theorem~4(2). For sufficiency, let $u \neq v$ be the two distinct odd-degree vertices of $G$, and form $G' = (u, v) :: G$. Adding the edge $(u, v)$ increases the degrees of $u$ and $v$ from odd to even while leaving all other degrees unchanged, so $\operatorname{allEvenDeg}(G')$. Moreover, $u$ and $v$ already have positive degree in $G$, so $\operatorname{EdgesConnected}(G')$. By Theorem~9, $G'$ admits an Eulerian circuit $T$. Rotating $T$ so that a step traversing $(u, v)$ appears first (\texttt{rotate\_closed\_to\_edge}) and deleting that first step yields an open trail of $G$ whose distinct endpoints are $u$ and $v$ (in one order or the other) and whose edges permute $G$.
\end{proof}

\section{Worked Examples and Computational Verification}

All examples below are defined and checked directly in \texttt{Paper39.lean} via Lean's kernel (\texttt{\#eval} and \texttt{decide}). Table~\ref{tab:examples} summarizes the handshaking check $\sum \deg = 2|E|$, degree sequences, odd-degree counts, connectivity, and Eulerian status.

\begin{table}[ht]
\centering
\begin{tabular}{@{}lcccccc@{}}
\toprule
Graph & $|V|$ & $|E|$ & $\sum\deg$ & Degree sequence & Odd count & Status \\
\midrule
K\"onigsberg & $4$ & $7$ & $14$ & $[5,3,3,3]$ & $4$ & Neither (proved) \\
$K_5$ & $5$ & $10$ & $20$ & $[4,4,4,4,4]$ & $0$ & Circuit (decomp: $7+3$) \\
$C_6$ & $6$ & $6$ & $12$ & $[2,2,2,2,2,2]$ & $0$ & Circuit (decomp: $6$) \\
$Q_3$ & $8$ & $12$ & $24$ & $[3,3,3,3,3,3,3,3]$ & $8$ & Neither (proved) \\
$K_{2,3}$ & $5$ & $6$ & $12$ & $[3,3,2,2,2]$ & $2$ & Open trail \\
\bottomrule
\end{tabular}
\caption{Summary of verified benchmark multigraphs computed via \texttt{\#eval} in \texttt{Paper39.lean}.}
\label{tab:examples}
\end{table}

In particular, we prove formally that neither the K\"onigsberg bridge graph nor the $3$-cube $Q_3$ admits an Eulerian circuit or an open Eulerian trail (\texttt{konigsberg\_no\_eulerian\_circuit}, \texttt{konigsberg\_no\_eulerian\_trail}, \texttt{cubeQ3\_no\_eulerian\_circuit}, \texttt{cubeQ3\_no\_eulerian\_trail}). The computable decomposer \texttt{decomposeClosedTrails} splits $K_5$ into two edge-disjoint closed trails of lengths $7$ (starting at vertex $0$) and $3$ (starting at vertex $2$), and splits $C_6$ into a single closed trail of length $6$ (starting at vertex $0$).

\section{Formal Verification Summary}

The formalization is contained in a single self-contained file \texttt{Paper39.lean} (namespace \texttt{HexagonPapers.Paper39}, standalone Lake package in \texttt{anc/}) targeting Lean~\texttt{v4.37.1} with zero external imports. Running \texttt{\#print axioms} confirms that every theorem depends exclusively on the standard axioms \texttt{propext}, \texttt{Classical.choice}, and \texttt{Quot.sound} (with \texttt{splice\_closed\_trails} depending only on \texttt{propext}), with zero \texttt{sorry}, zero \texttt{admit}, and zero \texttt{native\_decide}.

\begin{table}[ht]
\centering
\begin{tabular}{@{}lll@{}}
\toprule
Result & Lean Identifier & Axioms \\
\midrule
Handshaking lemma & \texttt{handshaking} & standard \\
Even odd-degree count & \texttt{oddDegCount\_even} & standard \\
Circuit $\Rightarrow$ all even degrees & \texttt{eulerian\_circuit\_imp\_even\_deg} & standard \\
Open trail $\Rightarrow$ two odd vertices & \texttt{eulerian\_trail\_imp\_two\_odd} & standard \\
Closed-trail splicing & \texttt{splice\_closed\_trails} & \texttt{propext} \\
Closed-trail decomposition & \texttt{even\_deg\_decompose\_closed\_trails} & standard \\
Hierholzer closure lemma & \texttt{hierholzer\_splice} & standard \\
Euler--Hierholzer theorem & \texttt{eulerian\_circuit\_iff} & standard \\
Eulerian trail theorem & \texttt{eulerian\_trail\_iff} & standard \\
K\"onigsberg impossibility & \texttt{konigsberg\_no\_eulerian\_circuit}, \texttt{\_trail} & standard \\
$Q_3$ impossibility & \texttt{cubeQ3\_no\_eulerian\_circuit}, \texttt{\_trail} & standard \\
\bottomrule
\end{tabular}
\caption{Main formally verified theorems in \texttt{HexagonPapers.Paper39}. ``Standard'' denotes the subset of \texttt{[propext, Classical.choice, Quot.sound]}.}
\label{tab:verification}
\end{table}


\begin{thebibliography}{9}
\bibitem{Euler1736}
L.~Euler.
\newblock Solutio problematis ad geometriam situs pertinentis.
\newblock \emph{Commentarii Academiae Scientiarum Petropolitanae}, 8:128--140, 1736.

\bibitem{Hierholzer1873}
C.~Hierholzer and C.~Wiener.
\newblock \"Uber die M\"oglichkeit, einen Linienzug ohne Wiederholung und ohne Unterbrechung zu umfahren.
\newblock \emph{Mathematische Annalen}, 6(1):30--32, 1873.

\bibitem{Diestel2017}
R.~Diestel.
\newblock \emph{Graph Theory}, volume 173 of \emph{Graduate Texts in Mathematics}.
\newblock Springer, 5th edition, 2017.
\end{thebibliography}
\end{document}